\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.32in,textheight=9in,headheight=14pt,headsep=17pt,footskip=26pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Transcendental spectral radii on explicit right-angled Artin groups},pdfauthor={Tom He}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\K}{\overline{\mathbb Q}}
\newcommand{\G}{\mathcal G}
\newcommand{\lo}{\operatorname{Log}}
\newcommand{\PV}{\operatorname{pv}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Transcendental spectral radii on explicit\\[3pt] right-angled Artin groups\par}
\vspace{12pt}
{\large Tom He\par}
\vspace{4pt}
{\small December 19, 2026\par}
\end{center}

\begin{abstract}
For every integer $r\ge 2$, the simple random walk on $(F_r\times F_r)*\mathbb Z$
with its standard symmetric generating set has transcendental spectral radius.
These finitely presented groups have decidable word problem, giving an affirmative
answer to Question 6.1 of Bodart and Osin. We express the radius in terms of
a Green function for the product of two regular trees and evaluate it at the
spectral edge. Baker's theorem on logarithms then gives the transcendence.
\end{abstract}

\section{The question and the example}

Let $S$ be a finite symmetric generating set of a group $G$. Write $p_n$ for the
probability that a product of $n$ independent uniform elements of $S$ equals the
identity. The spectral radius of the walk is
$\rho(G,S)=\limsup_{n\to\infty}p_n^{1/n}$.

Kassabov and Pak \cite[Question 7.2]{KP} asked whether a finitely presented
group can have transcendental spectral radius. Bodart and Osin
\cite[Theorem A]{BO} gave such examples using groups with undecidable word
problem. Their Theorem B gives a finitely generated example with decidable
word problem. They ask in \cite[Question 6.1]{BO} whether both finite
presentability and decidability can hold for the same example.

\begin{thm}\label{main}
Let $r\ge2$ be an integer. For the simple random walk on
\[
   G_r=(F_r\times F_r)*\Z
     =\langle a_1,\dots,a_r,b_1,\dots,b_r,c
          \mid [a_i,b_j]=1\ (1\le i,j\le r)\rangle
\]
with $S$ consisting of the displayed generators and their inverses, the spectral radius $\rho(G_r,S)$ is transcendental. In particular $G_2$ gives a presentation with five generators and four relators and a walk with ten equally likely steps.\end{thm}

Here $F_r$ denotes the free group of rank $r$. To decide the word problem,
reduce each syllable in $F_r\times F_r$ separately in its two coordinates and
write each cyclic syllable as a power of $c$. Delete trivial syllables and merge
adjacent ones in the same factor until the word is reduced. The free product
normal form theorem says that the original word represents the identity exactly
when the result is empty. The $4r+2$ steps in the theorem are distinct.

The proof has two parts. First, adjoining the cyclic free factor turns the
edge value of the Green function of $F_r\times F_r$ into the spectral radius.
A uniform derivative bound is essential for this step. Second, the two square
roots in the integral share a zero at the edge. This reduces the integral
to logarithms of algebraic numbers. For $r=2$ one of these logarithms is
real and nonzero, which already suffices to settle the existence question.

\smallskip
\noindent\textit{AI disclosure.} OpenAI ChatGPT generated the proposed proof and most of the
text. At the time of writing, no part of the argument had been checked and
understood by a human. The numerical checks do not constitute a verification.

\clearpage
\section{A free product with an infinite cyclic group}

For a finite symmetric generating set, let $a_n$ count the words of length $n$
representing the identity, including the empty word when $n=0$. Put
\[
  W(z)=\sum_{n\geq 0} a_n z^{-n-1},\qquad R=\limsup_{n\to\infty}a_n^{1/n}.
\]
We call $R$ the edge. For a generating set of size $m$ we have $\rho=R/m$.
The function $W$ is holomorphic on $|z|>R$. In each case below $0<R<\infty$,
so Pringsheim's theorem \cite[Theorem IV.6]{FS}, applied in the variable $1/z$,
gives a singularity at the positive real point $R$.

The following identity is classical in the study of random walks on free
products \cite{CS,W}. We include a derivation to specify our normalization.

\begin{lem}[Free product identity]\label{free}
Let $W_1,W_2$ be the resolvents of two groups with no identity steps. Let $\G$ be the resolvent of their free product for the union of the generating sets. The inverse functions at infinity, written as Laurent germs at $w=0$, satisfy
\[
   \G^{-1}(w)=W_1^{-1}(w)+W_2^{-1}(w)-1/w .
\]
\end{lem}
\begin{proof}
Here and below, $W^{-1}$ denotes the inverse under composition. For an isolated factor write $\eta_i(z)=z-1/W_i(z)$. First-return decomposition makes this the series of first returns of length $n$ weighted by $z^{-(n-1)}$. Denote the corresponding series in the free product, classified by the factor of the initial step, by $U,V$. There are no identity steps. Then
\[
 \G=(z-U-V)^{-1},\qquad U=\eta_1(z-V),\qquad V=\eta_2(z-U).
\]
Indeed, an excursion from a vertex of the first factor into the other factor must come back to the very same vertex before progressing in the first factor, by reduced normal form. Each of the $n-1$ internal visits of the first-factor skeleton can therefore carry an arbitrary sequence of second-type excursions. Each such slot changes $1/z$ to $1/(z-V)$. This decomposition is unique, including the empty sequence at any slot. Substitution gives $W_1(z-V)=W_2(z-U)=\G(z)$ and proves the identity.
\end{proof}

\begin{lem}[Transfer of the edge]\label{transfer}
Suppose $W=W_1$ has edge $R$, $w_*=W(R+)<\infty$ and
$0\le -W'(t)\le h<1/2$ for all $t>R$. Adjoining the free factor $\Z$ with
steps $\pm 1$ gives edge
\[
   z_*=R+\psi(w_*),\qquad
   \psi(w)=\frac{4w}{1+\sqrt{1+4w^2}}.
\]
\end{lem}
\begin{proof}
The cyclic resolvent is $J(z)=(z^2-4)^{-1/2}$ by the binomial series.
Since $J^{-1}(w)-1/w=\psi(w)$ near $0$, Lemma~\ref{free} gives
\[
     \G(F(t))=W(t),\qquad F(t)=t+\psi(W(t))
\]
for large real $t$. For $s=\sqrt{1+4w^2}$ we have $\psi'(w)=4/[s(1+s)]\le2$.
Thus $F'\ge1-2h>0$, and $F$ maps $(R,\infty)$ bijectively onto
$(z_*,\infty)$. Its local holomorphic inverses agree along that interval.
Consequently $W\circ F^{-1}$ continues $\G$ there, and Pringsheim's
theorem rules out an edge larger than $z_*$.

If the edge were smaller, $\G$ would be holomorphic at $z_*$ with
$\G(z_*)=w_*$. Then $T(z)=z-\psi(\G(z))$ would be holomorphic there and
agree with $F^{-1}$ on the right. Since $-W'(t)$ increases to a finite
limit as $t\downarrow R$ by its series and the bound above, we obtain
$T(z_*)=R$ and $T'(z_*)=1/F'(R+)>0$. Thus $\G\circ T^{-1}$ would extend
$W$ through $R$, a contradiction.
\end{proof}

\clearpage
\section{The product of two trees}

Put $D=2r$, $b=2\sqrt{D-1}$, and let $\mu$ be the spectral measure of the adjacency operator of the $D$-regular tree at one vertex. Its Cauchy transform and density are
\begin{align}
  g(z)&=\int\frac{\dd\mu(x)}{z-x}
  =\frac{2(D-1)}{(D-2)z+D\sqrt{z^2-b^2}}
  =\frac{(D-2)z-D\sqrt{z^2-b^2}}{2(D^2-z^2)},  \label{tree}\\
  \dd\mu(x)&=\frac{D}{2\pi}\frac{\sqrt{b^2-x^2}}{D^2-x^2}\,
                    \mathbf{1}_{[-b,b]}(x)\dd x . \label{mu}
\end{align}
Here the square root is asymptotic to $z$ at infinity, and the rationalized formula is used away from its removable singularities. For completeness, removal of the parent edge gives the forward resolvent $h=1/(z-(D-1)h)$, by first returns along a chosen edge. At the root $g=1/(z-Dh)$. The solutions asymptotic to $1/z$ give \eqref{tree}. Stieltjes inversion gives \eqref{mu}, since the first fraction in \eqref{tree} stays bounded at the endpoints and has no poles on the exterior real intervals. On compact real intervals the boundary values from above are continuous and bounded, so inversion leaves no singular part.

Let $H=F_r\times F_r$ and let $A$ be the adjacency operator of the tree.
We now use $W$ for the resolvent of $H$. Its adjacency operator is the sum
$A\otimes I+I\otimes A$. Taking the matrix coefficient at the pair of roots
in each power of this sum gives the moments of the convolution $\mu*\mu$.
Consequently
\begin{equation}\label{tensor}
 W(t)=\iint\frac{\dd\mu(x)\dd\mu(y)}{t-x-y},\qquad t>L=2b.
\end{equation}
The edge is $L$. Indeed, $|x+y|\le L$ on the support of the product
measure, and every interval $(L-\varepsilon,L]$ has positive
$\mu*\mu$-measure. Thus the $2n$-th roots of the even moments tend to $L$.

For $t>L$, the inequality
$(t-x-y)^2\geq 4(b-x)(b-y)$ gives
\begin{align*}
0<-W'(t)
&=\iint\frac{\dd\mu(x)\dd\mu(y)}{(t-x-y)^2}\\
&\le \frac14\left(\int\frac{\dd\mu(x)}{b-x}\right)^2
=\frac{D-1}{4(D-2)^2}\le \frac{3}{16}.
\end{align*}
Here we used monotone convergence and $g(b+)=\sqrt{D-1}/(D-2)$ in
\eqref{tree}. The uniform derivative bound ensures that
$w=W(L+)$ exists and is finite. Lemma~\ref{transfer} and the $2D+2$
choices of a step on $G_r$ give
\begin{equation}\label{rho}
 \rho(G_r,S)=\frac{L+\psi(w)}{2D+2},\qquad
 w=\frac{2y}{4-y^2},\qquad y=\psi(w)\in(0,2).
\end{equation}
Since $L$ is algebraic, it now suffices to prove that $w$ is transcendental.

\clearpage
\section{Evaluation at the edge}
\begingroup
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\setlength{\jot}{3pt}

Recall that $L=2b$ and put
\[
   a=D-b,\quad c=D+b,\quad M=L^2-a^2,\quad N=c^2-L^2 .
\]
Thus $a>0$, $N>0$, $M+N=4Db$, and $M=0$ is impossible since $D^2=36(D-1)$ has no integer solution. We use $g_0(s)=g(s)$ for $s>b$ and
\[
     g_0(s)=\frac{(D-2)s}{2(D^2-s^2)}\quad(-b<s<b).
\]
In the latter interval $g_0(s)=\PV\int(s-x)^{-1}\dd\mu(x)$ by the real part of \eqref{tree}. To see the principal value statement, subtract the density at $s$ on a small symmetric interval. The constant part has zero real integral there, and the remainder admits dominated convergence as $s+\ii\varepsilon\to s$.

\begin{prop}\label{eval}
The endpoint transform is
\begin{align}
  w&=\frac{D-2}{4}\{g_0(D-L)-g(D+L)\}
               -\frac{D^2}{4\pi}I, \label{value}\\
  (M+N) I&=\sqrt N\arctan\frac L{\sqrt N}-
   \begin{cases}
   \displaystyle\frac{\sqrt M}{2}\log\frac{L+\sqrt M}{L-\sqrt M}, & M>0,\\[5pt]
   \displaystyle\sqrt{-M}\arctan\frac L{\sqrt{-M}}, & M<0 .
   \end{cases} \label{int}
\end{align}
\end{prop}
\begin{proof}
Integrating out $y$ in \eqref{tensor} and taking the limit gives
$w=\int g(L-x)\dd\mu(x)$ by monotone convergence.
For the rational term in \eqref{tree}, use
$2z/(D^2-z^2)=1/(D-z)-1/(D+z)$.
By symmetry of $\mu$ the first fraction, evaluated at $z=L-x$, integrates to
$g_0(D-L)$, where $D-L>-b$. The second gives $g(D+L)$.

For the term containing a square root, set $v=b-x$. The numerator and
denominator simplify because
\begin{align*}
 \sqrt{b^2-(b-v)^2}\sqrt{(b+v)^2-b^2}&=v\sqrt{L^2-v^2},\\
 (D^2-(b-v)^2)(D^2-(b+v)^2)&=(a^2-v^2)(c^2-v^2).
\end{align*}
The integral remaining after taking out $-D^2/(4\pi)$ is
\[
 I=\PV\int_0^L\frac{v\sqrt{L^2-v^2}\dd v}{(a^2-v^2)(c^2-v^2)}
  =\PV\int_0^L\frac{s^2\dd s}{(s^2-M)(s^2+N)}
\]
by $s=\sqrt{L^2-v^2}$. When $a<L$ both split terms use the same deletion $|v-a|<\varepsilon$. Their sum converges to the ordinary integral because $g(D)$ is finite. Under the change of variable at this simple pole the two deleted widths have ratio tending to one, so the logarithmic correction tends to zero. When $a>L$ there is no pole.

The last integrand is
$\bigl(M/(s^2-M)+N/(s^2+N)\bigr)/(M+N)$. Integration gives
\eqref{int}, using $\log|(s-\sqrt M)/(s+\sqrt M)|/(2\sqrt M)$ as a primitive
of $1/(s^2-M)$ for $M>0$.
\end{proof}

\clearpage
\endgroup
\section{Transcendence of the edge value}

By Baker's theorem \cite[Theorem 1.5 and Chapter 6]{B},
any logarithms of nonzero algebraic numbers that are linearly independent over
$\Q$ remain linearly independent over $\K$. One may fix any determinations of
the logarithms. In particular $\ii\pi$ is a logarithm of $-1$, and for positive algebraic $x$,
\[
          2\ii\arctan x=\lo\frac{1+\ii x}{1-\ii x}.
\]
The two values $g_0(D-L)$ and $g(D+L)$ in \eqref{value} are algebraic
by their explicit formulas. Hence if $w$ were algebraic, we would have
$I\in\pi\K$. We show that this is impossible in both cases of \eqref{int}.

\noindent\textbf{Case 1. $M>0$.}
This covers $4\le D\le34$ for even $D$. The real logarithm in \eqref{int} is nonzero since $0<\sqrt M<L$. Choose a basis for the rational span of
$2\ii\arctan(L/\sqrt N)$ and $\ii\pi$ from these two logarithms.
Adjoining the real logarithm preserves rational linear independence since both
of the original logarithms are purely imaginary. Its coefficient in \eqref{int} is nonzero and algebraic. Baker's theorem applied to this basis together with the real logarithm excludes $I\in\pi\K$. The case $D=4$ alone answers \cite[Question 6.1]{BO}.

\par\medskip\noindent\textbf{Case 2. $M<0$.}
Here $D\ge36$. For $x=a,c$ set
\[
    \lambda_x=\frac{\sqrt{x^2-L^2}+\ii L}{\sqrt{x^2-L^2}-\ii L},
   \qquad
    \lambda_x+\lambda_x^{-1}=2-\frac{4L^2}{x^2}.
\]
We claim that at some finite place exactly one of $\lambda_a$ and $\lambda_c$
is a unit. Work in a number field containing $a,c,L,\lambda_a,\lambda_c$. Let $v$ be an additive valuation at a finite place. The numbers $a,c$ are algebraic integers. A nonzero algebraic number $\lambda$ has $v(\lambda)=0$ exactly when $\lambda+\lambda^{-1}$ is integral there. Indeed, unequal valuations cannot cancel when $v(\lambda)\ne0$.

If an odd prime $\ell$ divides $D-2$, use any place above $\ell$. Then $4L^2=64(D-1)$ is a unit. Exactly one of $a,c$ has positive valuation, since $ac=(D-2)^2$ and $c-a=4\sqrt{D-1}$ is a unit. Exactly one of $\lambda_a,\lambda_c$ is therefore a nonunit. 

If $D-2=2^s$, then $s\ge6$. Choose a place above $2$ and normalize $v(2)=1$. The sum of the valuations of $a,c$ is $2s$, and $v(c-a)=2$. They cannot be equal, as equality would force both to be $s>2$. Thus they are $2,2s-2$ in some order. Since $v(4L^2)=6$, again precisely one of $\lambda_a,\lambda_c$ is a nonunit.

Taking principal logarithms, we have
\[
\lo\lambda_a=2\ii\arctan(L/\sqrt{-M}),\qquad
\lo\lambda_c=2\ii\arctan(L/\sqrt N).
\]
A rational relation among $\lo\lambda_a,\lo\lambda_c,\ii\pi$, after clearing denominators and exponentiating, must therefore have zero coefficient at the nonunit logarithm. Indeed, applying $v$ to the resulting multiplicative relation kills both units, including $-1$. Append the logarithm of the nonunit to a rational basis chosen from the other two logarithms. In \eqref{int} its coefficient is nonzero and algebraic. Baker's theorem again excludes $I\in\pi\K$. This proves Theorem~\ref{main} by \eqref{rho}.\hfill$\square$

\clearpage
\section{The walk with ten possible steps}

For the smallest rank in Theorem~\ref{main} the group has presentation
\[
 G_2=\langle a_1,a_2,b_1,b_2,c\mid
 [a_1,b_1]=[a_1,b_2]=[a_2,b_1]=[a_2,b_2]=1\rangle .
\]
The walk chooses uniformly from these five generators and their inverses.
Put $D=4$, $L=4\sqrt3$, $M=20+16\sqrt3$ and $N=16\sqrt3-20$.
In this case the general formulas reduce to
\begin{align*}
 w&=\frac12\left(\frac{4-L}{16-(4-L)^2}
       -\frac{3}{4+L+2\sqrt{(4+L)^2-12}}\right)\\
  &\quad -\frac{4}{\pi(M+N)}
 \left(\sqrt N\arctan\frac L{\sqrt N}-
 \frac{\sqrt M}{2}\log\frac{L+\sqrt M}{L-\sqrt M}\right),\\[3pt]
 \rho(G_2,S)&=\frac1{10}\left(L+\frac{4w}{1+\sqrt{1+4w^2}}\right).
\end{align*}
In particular $0<\sqrt M<L$. The real logarithm in the first case of
Section~5 has nonzero coefficient, so the valuation argument of the second
case is unnecessary for this example.

Numerically, $w\approx 0.195429995877865$ and $\rho(G_2,S)\approx 0.730517701824840$.
One can also check the normalization without evaluating any integral.
Near infinity the free product identity gives
$\G(z)=W(z-\psi(\G(z)))$. Expanding this equation with the tree moments
from \eqref{tree} gives the following closed word counts on $G_2$.
\[
\begin{array}{c|rrrrrrr}
 n&0&2&4&6&8&10&12\\ \hline
 a_n&1&10&222&6\,436&214\,014&7\,742\,060&296\,597\,676
\end{array}
\]
The probabilities are $a_n/10^n$. Odd counts vanish since sending every
generator to $1\in\Z/2\Z$ defines a homomorphism. The argument for
transcendence uses only the exact expressions above.

\end{document}